\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}
\newcommand{\la}{\lambda}
\newcommand{\tht}{\theta}
\newcommand{\ws}{w^*}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\ymax}{\bar y}
\newcommand{\dV}{\Delta V}
\DeclareMathOperator{\artanh}{artanh}
\definecolor{cbblue}{RGB}{0,114,178}
\definecolor{cborange}{RGB}{213,94,0}
\title{Planar Ricker competition: local stability implies global stability when one growth rate is at most 1}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The planar Ricker map $F(x,y)=(xe^{r-x-ay},\,ye^{s-y-bx})$ with $r,s,a,b>0$ describes two competing species in discrete generations. It is an open conjecture that a locally asymptotically stable fixed point with both species present attracts every orbit that starts with both species present. We prove the following.

The conjecture holds if $\min(r,s)\le1$. The other growth rate is arbitrary, also where the species alone is chaotic.

If $\min(r,s)>1$ and $\max(r,s)>2$, the conjecture holds under two explicit conditions. For the same range we give a second criterion, an iteration of bounds that ends in an inequality in one variable. It covers all cases with $\max(r,s)>2$ of the previous best condition.

For $ab<1$ a 2-cycle in the open quadrant exists if and only if the fixed point is linearly unstable. So the period doubling of a stable fixed point is always supercritical.

For $ab<1$ there is a compact attractor in the open quadrant, however irregular the dynamics of each species alone is.

The proofs combine a quadratic Lyapunov function, in which logarithmic means of the old and new coordinates play the role of a fixed point, with a slow variable that is controlled on the attractor.
\end{abstract}

\section{Introduction}

The Ricker map $x\mapsto xe^{r-x}$ is a standard model for a population with discrete generations. For large growth rates $r$ its dynamics is chaotic. For two competing species the model becomes
\[ F(x,y)=\bigl(xe^{X},\,ye^{Y}\bigr),\qquad X=r-x-ay,\quad Y=s-y-bx,\qquad r,s,a,b>0 . \]
Throughout, $w=(x,y)$, $c=ab$, and $\ws=(p,q)$ denotes a positive fixed point, that is, $p,q>0$ and $X=Y=0$ at $\ws$.

\paragraph{Question.} If $\ws$ is locally asymptotically stable, does every orbit that starts with both species present converge to it? This is an open conjecture \cite{baigent,naderi}. A parameter region with a positive answer was given in \cite{wu}. The previous best results are a positive answer for $r,s\le2$ \cite{baigent}, and a positive answer for $r\ge2$ under an additional explicit condition \cite[Theorem 2.14]{naderi}, which requires $be^{r-1}<s$.

\paragraph{Linear stability.} Local asymptotic stability forces $c<1$. If $c>1$, then the derivative $DF(\ws)$ has an eigenvalue above 1, and if $c=1$, then $\ws$ lies on a line of fixed points. For $c<1$ consider the condition
\begin{equation}\label{eq:LS}
p<2,\qquad q<2,\qquad J:=\frac{cpq}{(2-p)(2-q)}<1 .
\end{equation}
This is linear stability of $\ws$, and the only way to lose it is an eigenvalue $-1$ (Section \ref{sec:cycles}). We say that $\ws$ is \emph{globally asymptotically stable} if it is stable and attracts every orbit that starts in the open quadrant $\{x>0,\ y>0\}$.

\paragraph{Results.}

\begin{theorem}[2-cycles]\label{thm:cycles}
Let $c<1$. Then $F$ has a 2-cycle in the open quadrant if and only if $p\ge2$ or $q\ge2$ or $J>1$. So a stable $\ws$ never coexists with a 2-cycle in the open quadrant. The period doubling of $\ws$ at $J=1$ with $p,q<2$ is supercritical along the whole stability boundary: the small 2-cycle exists only on the unstable side and is stable near the bifurcation.
\end{theorem}

The subcritical period doubling observed numerically in \cite{kulakov} is a different transition: there a second eigenvalue passes $-1$ at a coexistence point that is already unstable.

\begin{theorem}[no attractor with one species]\label{thm:perm}
Let $c<1$. For every invariant probability measure on one of the axes without mass at $0$, the mean growth exponent of the missing species is positive, however irregular the dynamics on the axis is. There is a compact invariant set $\cA$ in the open quadrant that attracts every compact subset of the open quadrant.
\end{theorem}

\begin{theorem}[one growth rate at most 1]\label{thm:main}
Let $\min(r,s)\le1$. If $\ws$ is locally asymptotically stable, then it is globally asymptotically stable. More precisely, $\ws$ is globally asymptotically stable if $c<1$, $p,q<2$ and $J\le1$, so also on the boundary $J=1$, and for $c<1$ it is unstable if $p\ge2$, $q\ge2$ or $J>1$.
\end{theorem}

The other growth rate in Theorem \ref{thm:main} is arbitrary. The next two theorems allow both growth rates to exceed 1. For $c<1$ let $\mu>\la$ be the eigenvalues of
\begin{equation}\label{eq:G}
G=\begin{pmatrix}p&ap\\ bq&q\end{pmatrix},\qquad\text{and let}\qquad \al=\mu-p,\quad \be=aq,\quad \tht=\frac{\al}{\be}.
\end{equation}

\begin{theorem}[both rates above 1]\label{thm:ext}
Let $c<1$, $p,q<2$, $J\le1$ and $r>2$, so that $s<2$. Put $\ymax=s$ for $s\le1$ and $\ymax=e^{s-1}$ for $s>1$. Then $\ws$ is globally asymptotically stable if the following two conditions hold.
\begin{itemize}
\item[(B1)] $\al(1-\tht)\le1$.
\item[(B2)] $\la\ymax\le q$; or, alternatively, $\la\le1$ and $\be H(\ymax/q)\ge\al H(1/\la)$, where $H(u)=\ln u-\la(u-1)$.
\end{itemize}
Condition (B1) is automatic for $q\le1$ or $p\ge1$. The case $s>2$ is the mirror image.
\end{theorem}

\begin{theorem}[an iterative criterion for $r>2>s$]\label{thm:iter}
Let $c<1$ and $r>2>s$. If the inequality in one variable to which the explicit iteration of bounds of Section \ref{sec:iter} leads holds after some number of steps, then $\ws$ is globally asymptotically stable. This criterion covers all cases with $r>2$ of \cite[Theorem 2.14]{naderi}.
\end{theorem}

A positive fixed point with $c<1$, $p,q<2$ and $J\le1$ does not exist if $r,s\ge2$, except for $r=s=2$ (Section \ref{sec:main}). So what remains of the conjecture is the range $1<\min(r,s)<2<\max(r,s)$, see Figure \ref{fig:region}. Table \ref{tab:share} shows which share of the linearly stable cases in this range is covered by Theorems \ref{thm:ext} and \ref{thm:iter}. It is estimated in double precision from random parameters: $r\in[2,R]$, $s\in[1,2]$ and $r-as\in[0,2]$ are uniform, and $c$ is uniform in $[0,\min(1,as/r)]$. For $\min(r,s)\le1$ the share is $100\%$ by Theorem \ref{thm:main}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.05cm,font=\small]
\fill[gray!22] (0,0) rectangle (2,2);
\fill[cbblue!30] (2,0) rectangle (5,1);
\fill[cbblue!30] (0,2) rectangle (1,4.6);
\fill[cborange!22] (2,1) rectangle (5,2);
\fill[cborange!22] (1,2) rectangle (2,4.6);
\draw[densely dashed] (2,1)--(5,1) (1,2)--(1,4.6);
\draw (0,2)--(5,2) (2,0)--(2,4.6);
\draw[->] (0,0)--(5.35,0) node[right] {$r$};
\draw[->] (0,0)--(0,4.95) node[above] {$s$};
\foreach \i in {1,2} {\draw (\i,0.06)--(\i,-0.06) node[below] {$\i$}; \draw (0.05,\i)--(-0.05,\i) node[left] {$\i$};}
\node at (1,1) {known \cite{baigent}};
\node at (3.5,0.5) {Theorem \ref{thm:main}};
\node[rotate=90] at (0.5,3.3) {Theorem \ref{thm:main}};
\node at (3.5,1.5) {Theorems \ref{thm:ext}, \ref{thm:iter}: in part};
\node[rotate=90] at (1.5,3.3) {in part};
\node at (3.5,3.3) {$\ws$ never stable};
\end{tikzpicture}
\caption{The plane of the two growth rates. In the grey square, in the strips $\min(r,s)\le1$ and in part of the strips $1<\min(r,s)<2$, local stability of $\ws$ implies global stability. For $r,s\ge2$, not both equal to 2, a positive fixed point is never stable.}\label{fig:region}
\end{figure}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
 & Theorem \ref{thm:ext} & Theorem \ref{thm:iter} & either\\
\midrule
$R=6$ & $83.1\%$ & $86.5\%$ & $95.6\%$\\
$R=30$ & $58.2\%$ & $66.3\%$ & $76.2\%$\\
\bottomrule
\end{tabular}
\caption{Estimated share of the linearly stable cases with $2<r<R$ and $1<s<2$ that the two theorems cover.}\label{tab:share}
\end{table}

\section{Linear stability and 2-cycles}\label{sec:cycles}

Since $X=Y=0$ at $\ws$, we have $r=p+aq$ and $s=q+bp$. For $c\neq1$ the point $\ws$ is the only solution of $X=Y=0$. The derivative is $DF(\ws)=I-G$ with $G$ from \eqref{eq:G}, where $\det G=pq(1-c)$. If $c>1$, then $G$ has a negative eigenvalue, so $DF(\ws)$ has an eigenvalue above 1. Let $c<1$. Then $G$ has two different positive eigenvalues, since $(p-q)^2+4cpq>0$ and $\det G>0$. So the eigenvalues of $DF(\ws)$ are below 1, and they exceed $-1$ exactly if both eigenvalues of $G$ are below 2. This is condition \eqref{eq:LS}. The eigenvalues $\mu>\la$ of $G$ are the roots of $(p-z)(q-z)=cpq$, and hence $\mu>\max(p,q)$ and $0<\la<\min(p,q)$. If $p\ge2$, $q\ge2$ or $J>1$, then $\mu>2$ and $\ws$ is unstable. If $p,q<2$ and $J\le1$, then $\mu\le2$.

\begin{proof}[Proof of Theorem \ref{thm:cycles}: existence of 2-cycles]
Let $(x_1,y_1)$ and $(x_2,y_2)$ form a 2-cycle in the open quadrant, with exponents $X_1,X_2$ and $Y_1,Y_2$. Multiplying the two steps gives $X_1+X_2=0=Y_1+Y_2$. As $X$ and $Y$ are affine and $c<1$, the mean of the two points is $\ws$. So the points are $(p+\xi,q+\eta)$ and $(p-\xi,q-\eta)$ with $|\xi|<p$ and $|\eta|<q$. Then $X_1=-\xi-a\eta=\ln\frac{p-\xi}{p+\xi}$, and the same holds for $Y_1$. With
\[ f_p(u):=2\artanh(u/p)-u \]
the 2-cycles are therefore the solutions $(\xi,\eta)\neq(0,0)$ of
\begin{equation}\label{eq:cycle}
f_p(\xi)=a\eta,\qquad f_q(\eta)=b\xi .
\end{equation}
The function $f_p$ is odd and strictly convex on $(0,p)$, with $f_p'(0)=2/p-1$ and $f_p(u)\to\infty$ for $u\to p$.

\emph{No 2-cycle for $p,q<2$ and $J\le1$.} Here $f_p(u)>(2/p-1)u>0$ for $u>0$, and likewise for $f_q$. By \eqref{eq:cycle} the numbers $\xi$ and $\eta$ are nonzero and of equal sign, and without loss of generality they are positive. Multiplication of the two equations gives
\[ c\,\xi\eta=f_p(\xi)f_q(\eta)>\Bigl(\frac2p-1\Bigr)\Bigl(\frac2q-1\Bigr)\xi\eta\ge c\,\xi\eta , \]
a contradiction.

\emph{Existence in the other cases.} By symmetry it suffices to consider $p\ge2$, and $p,q<2$ with $J>1$. For $0<\eta<q$ let $\xi_1(\eta)$ be the largest root in $(0,p)$ of $f_p(\xi_1)=a\eta$, and let $\xi_2(\eta)=f_q(\eta)/b$. Both are continuous. As $\eta\to q$, we have $\xi_2\to\infty$, while $\xi_1<p$. For small $\eta>0$ we have $\xi_1>\xi_2$, for the following reasons.
\begin{itemize}
\item If $p>2$, then $\xi_1$ tends to the positive zero of $f_p$, while $\xi_2\to0$.
\item If $p=2$, then $\xi_1$ is asymptotically a constant times $\eta^{1/3}$, while $\xi_2=O(\eta)$.
\item If $p,q<2$ and $J>1$, then $\xi_1\sim a\eta/(2/p-1)$ and $\xi_2\sim(2/q-1)\eta/b$, and the first coefficient is larger because $J>1$ means $c>(2/p-1)(2/q-1)$.
\end{itemize}
So $\xi_1=\xi_2$ for some $\eta\in(0,q)$, and this gives a solution of \eqref{eq:cycle} with $0<\xi<p$ and $0<\eta<q$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:cycles}: the period doubling]
Let $A_p=2/p-1$ and $B_q=2/q-1$, both positive. Then $J\le1$ means $c\le A_pB_q$. Inserting the expansion $f_p(u)=A_pu+2u^3/(3p^3)+\dots$ and the one of $f_q$ into \eqref{eq:cycle} gives for the small 2-cycle
\begin{equation}\label{eq:amp}
c-A_pB_q=\frac23\Bigl(\frac{B_q}{p^3}+\frac{A_p^3}{a^2q^3}\Bigr)\xi^2+O(\xi^4),
\end{equation}
with a strictly positive coefficient on the whole boundary $c=A_pB_q$. At $J=1$ the eigenvalues of $G$ are $\mu=2$ and $\la=p+q-2\in(0,2)$. So $DF(\ws)$ has the eigenvalues $-1$ and $1-\la$ with $|1-\la|<1$. From $(2-\mu)(2-\la)=(2-p)(2-q)-cpq=pq(A_pB_q-c)$ it follows that
\[ \nu:=\mu-2=\frac{pq(c-A_pB_q)}{2-\la} \]
has the sign of $c-A_pB_q$ and crosses 0 at nonzero speed as $c-A_pB_q$ does. On the centre manifold the map is $u\mapsto-(1+\nu)u+\ell u^3+\dots$ after removal of the quadratic term. Its small 2-cycle satisfies $\nu=\ell u^2(1+o(1))$. As $u$ is proportional to $\xi$ to first order, with a nonzero factor, \eqref{eq:amp} gives $\ell>0$. So the small 2-cycle exists for $\nu>0$, that is, on the unstable side. Its multiplier on the centre manifold is $(-1-\nu+3\ell u^2+\dots)^2=1-4\nu+o(\nu)<1$, and the other multiplier is close to $(1-\la)^2<1$. So the cycle is stable near the bifurcation.
\end{proof}

\section{Proof of Theorem \ref{thm:perm}}

On the $x$-axis the map is $x\mapsto xe^{r-x}$, and every positive orbit is eventually bounded and bounded away from 0. For an invariant probability measure there without mass at 0, the mean of $\ln x$ does not change under $F$, so the mean of $x$ is $r$. The mean growth exponent of the missing species is then $s-br=q(1-c)>0$. The $y$-axis is symmetric, with $r-as=p(1-c)>0$. This proves the first statement.

The box $\mathcal K=[0,e^{r-1}]\times[0,e^{s-1}]$ contains the image under $F$ of the closed quadrant, because $xe^{r-x}\le e^{r-1}$ and $ye^{s-y}\le e^{s-1}$. The axes and the open quadrant are each forward invariant. Take $P(w)=xy$. Then $P(F(w))=P(w)e^{X+Y}$ with a continuous factor. At the origin the exponent is $X+Y=r+s>0$. Along a positive orbit on the $x$-axis the averages of $X$ tend to 0, because the orbit is bounded and bounded away from 0, and hence the averages of $x$ tend to $r$ and those of $Y$ to $s-br>0$. The $y$-axis is symmetric. So at every boundary point in $\mathcal K$ some finite sum of the exponents $X+Y$ along the orbit is positive, and by compactness this holds uniformly. The average Lyapunov theorem \cite{hutson}, which needs continuity of the map but not invertibility, gives a compact absorbing set in the open quadrant. The set $\cA$ is the intersection of the images of this absorbing set. \qed

\medskip
From now on $\cA$ is the set of Theorem \ref{thm:perm}. It satisfies $F(\cA)=\cA$. If $\cA=\{\ws\}$, then $\ws$ is globally asymptotically stable, because a fixed point that attracts every compact subset of the open quadrant is stable. Also $\ws\in\cA$ in all cases.

\section{A quadratic function and two increments}

Let
\begin{equation}\label{eq:V}
V(w)=b(x-p)^2+2c(x-p)(y-q)+a(y-q)^2,\qquad \dV(w)=V(F(w))-V(w).
\end{equation}
The form $V$ is positive definite for $c<1$, since its determinant is $ab-c^2=c(1-c)$.

\begin{lemma}\label{lem:V}
Let $c<1$ and let $w$ be a point of the open quadrant.
\begin{enumerate}[label=(\roman*)]
\item If $2-r+ay>0$, $2-s+bx>0$ and $(2-r+ay)(2-s+bx)>cxy$, then $\dV(w)<0$ unless $w=\ws$. For $r>2>s$ this region is
\[ \cD=\{(x,y):\ x,y>0,\ a(2-s)y>(r-2)(bx+2-s)\}. \]
\item Let $(u_1,u_2)=\frac12(w+F(w))$. If $u_1,u_2<2$ and $(2-u_1)(2-u_2)>c\,u_1u_2$, then $\dV(w)<0$ unless $w=\ws$. So $\dV(w)<0$ as soon as the midpoint of $w$ and $F(w)$ lies where a fixed point would be stable.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $(d_1,d_2)=F(w)-w$. The matrix of $V$ maps $w-\ws$ to $(-bX,-aY)$, so
\begin{equation}\label{eq:dV}
\dV=b(d_1^2-2Xd_1)+a(d_2^2-2Yd_2)+2c\,d_1d_2 .
\end{equation}

(i) Let $P_1=e^X-1$ and $P_2=e^Y-1$, so that $d_1=xP_1$ and $d_2=yP_2$. With $x=(r-ay)-X$ we get
\[ xP_1^2-2XP_1=-(2-r+ay)P_1^2-P_1\bigl[(X-2)e^X+X+2\bigr]. \]
The bracket has the sign of $X$, since it is 0 at $X=0$ and has the derivative $(X-1)e^X+1\ge0$. So the last term is at most 0, and it is negative for $X\ne0$. The same holds for $Y$. Hence
\[ \dV\le-\bigl[bx(2-r+ay)P_1^2-2cxyP_1P_2+ay(2-s+bx)P_2^2\bigr]. \]
Under the assumptions this is a negative definite form in $(P_1,P_2)$, and $P_1=P_2=0$ holds in the open quadrant only at $\ws$. For $r>2>s$ the product condition reads
\begin{equation}\label{eq:prod}
(2-r)(2-s)+(2-r)bx+(2-s)ay>0,
\end{equation}
which is the inequality in the definition of $\cD$, and this inequality implies $ay>r-2$. The condition $2-s+bx>0$ is automatic.

(ii) Let $T=\tanh(X/2)$ and $U=\tanh(Y/2)$. Then $d_1=2u_1T$ and $d_2=2u_2U$, and $XT\ge2T^2$, with strict inequality for $X\neq0$. Hence
\[ \dV\le-4\bigl[b\,u_1(2-u_1)T^2-2c\,u_1u_2TU+a\,u_2(2-u_2)U^2\bigr], \]
and the bracket is positive definite.
\end{proof}

\begin{lemma}[two exact increments]\label{lem:inc}
The functions $\Lambda_1(w)=\ln y-b\ln x$ and $\Lambda_2(w)=\ln x-a\ln y$ satisfy
\[ \Lambda_1(F(w))-\Lambda_1(w)=(1-c)(q-y),\qquad \Lambda_2(F(w))-\Lambda_2(w)=(1-c)(p-x). \]
\end{lemma}
\begin{proof}
The increments are $Y-bX=s-br-(1-c)y$ and $X-aY=r-as-(1-c)x$, and $s-br=(1-c)q$, $r-as=(1-c)p$.
\end{proof}

So $\Lambda_1$ can fall only while $y>q$, however irregular $x$ is. This replaces a control of the possibly chaotic dynamics of $x$.

\section{Proof of Theorem \ref{thm:iter}}\label{sec:iter}

Let $c<1$ and $r>2>s$. It suffices to show $\cA=\{\ws\}$. As in Theorem \ref{thm:ext} let $\ymax=s$ for $s\le1$ and $\ymax=e^{s-1}$ for $s>1$. Let further
\[ k=\begin{cases}q&\text{if }s\le1,\\ \min\bigl\{q,\ \ymax e^{(1-c)(q-\ymax)}\bigr\}&\text{if }s>1,\end{cases}\qquad\qquad K=\max_{0<x\le p}xe^{(1-c)(p-x)} . \]

\begin{lemma}[bounds]\label{lem:bounds}
Let $M\ge\max_\cA x$ and $0\le m\le\min_\cA y$. Then on $\cA$
\[ y\le\ymax,\qquad y\ge k\Bigl(\frac xM\Bigr)^b,\qquad\text{and, if }m>0,\qquad x\le K\Bigl(\frac ym\Bigr)^a . \]
Let $\cS(M,m)$ be the set of all $(x,y)$ with $0<x\le M$, $y>0$ and $m\le y\le\ymax$ that satisfy these inequalities. Then
\[ \max_\cA x\le M':=\sup_{\cS(M,m)}xe^X,\qquad \min_\cA y\ge m':=\inf\{ye^Y:\ (x,y)\in\cS(M,m),\ y+bx\ge s\}. \]
\end{lemma}
\begin{proof}
Every point of $\cA$ is $F(z)$ for some $z\in\cA$. Write $z=(x,y)$.

\emph{Upper bound for $y$.} We have $ye^Y\le ye^{s-y}\le e^{s-1}$, which is the claim for $s>1$. If $s\le1$, then $y\le e^{s-1}\le1$ on $\cA$, and $u\mapsto ue^{s-u}$ is increasing on $(0,1]$. So the maximum $y_1$ of $y$ on $\cA$ satisfies $y_1\le y_1e^{s-y_1}$, and hence $y_1\le s$.

\emph{Lower curve.} Let $\Lambda_1$ take its minimum over $\cA$ at $F(z)$ with $z\in\cA$. Then $\Lambda_1(z)\ge\Lambda_1(F(z))$, so $y\ge q$ by Lemma \ref{lem:inc}, and
\[ \min_\cA\Lambda_1=\ln y+(1-c)(q-y)-b\ln x\ \ge\ \min_{q\le u\le\ymax}\bigl[\ln u+(1-c)(q-u)\bigr]-b\ln M . \]
The bracket is concave in $u$, so its minimum is at an endpoint. For $s\le1$ it is increasing, because $1/u\ge1>1-c$, so its minimum is at $u=q$. In both cases the minimum is $\ln k$, and $\Lambda_1\ge\ln k-b\ln M$ on $\cA$ is the claim.

\emph{Upper curve.} Let $\Lambda_2$ take its maximum over $\cA$ at $F(z)$. Then $x\le p$ by Lemma \ref{lem:inc}, so $\max_\cA\Lambda_2=\ln x+(1-c)(p-x)-a\ln y\le\ln K-a\ln m$.

\emph{New bounds.} The three inequalities give $\cA\subset\cS(M,m)$, so the bound by $M'$ is clear. If $y$ is minimal over $\cA$ at $F(z)$ with $z=(x,y)$, then $y\ge ye^Y$. So $Y\le0$, that is, $y+bx\ge s$, and the minimum is at least $m'$.
\end{proof}

\paragraph{The criterion.} Start with $M_0=e^{r-1}$ and $m_0=0$. Given $M_i$ and $m_i$, let $M'$ and $m'$ be the bounds of Lemma \ref{lem:bounds} for $M=M_i$ and $m=m_i$, and let $M_{i+1}=\min(M_i,M')$ and $m_{i+1}=\max(m_i,m')$. The precise form of Theorem \ref{thm:iter} is:
\begin{equation}\label{eq:crit}
\text{if }\cS(M_i,m_i)\subset\cD\text{ for some }i,\text{ then }\ws\text{ is globally asymptotically stable.}
\end{equation}
Since the inequality that defines $\cD$ is a lower bound for $y$, this is a condition in one variable: for each $x\in(0,M_i]$ that occurs in $\cS(M_i,m_i)$ one tests the lowest admissible $y$.

\begin{proof}[Proof of \eqref{eq:crit}]
By Lemma \ref{lem:bounds} and induction, $\cA\subset\cS(M_i,m_i)\subset\cD$. Let $V$ be maximal over $\cA$ at $F(z)$ with $z\in\cA$. Then $V(z)\le V(F(z))$, so $z=\ws$ by Lemma \ref{lem:V}(i). So the maximum of $V$ over $\cA$ is $V(\ws)=0$, and $\cA=\{\ws\}$.
\end{proof}

Linear stability is not assumed. Since $\ws\in\cS(M_i,m_i)$, the hypothesis of \eqref{eq:crit} implies it. By symmetry there is a version for $r<2<s$.

\paragraph{Comparison with the earlier condition.} Let $r>2$, let $\ws$ be linearly stable, and let $e_0=be^{r-1}$. The condition of \cite[Theorem 2.14]{naderi} reads
\[ e_0<s\qquad\text{and}\qquad (s-e_0)\,e^{s-e^{s-1}-e_0}>\frac{r-2}{a}\Bigl(\frac{e_0}{2-s}+1\Bigr), \]
where $s<2$ follows from \eqref{eq:LS}, see Section \ref{sec:main}. In the first step of the iteration, $x\le e^{r-1}$ gives $y\ge s-bx\ge s-e_0$ in the definition of $m'$. There $ye^Y\ge ye^{s-y-e_0}$, which is unimodal in $y$, so on the range $s-e_0\le y\le e^{s-1}$ it is at least its value at one of the two ends. Hence
\[ m_1\ge\min\bigl(s-e_0,\ e^{s-1}e^{s-e^{s-1}-e_0}\bigr)\ge(s-e_0)\,e^{s-e^{s-1}-e_0}, \]
because $s-e_0\le s\le e^{s-1}$. By the condition, $a(2-s)m_1>(r-2)(be^{r-1}+2-s)$. So $\cS(M_1,m_1)\subset\cD$, and \eqref{eq:crit} applies. This completes the proof of Theorem \ref{thm:iter}. For $r=2>s$ the inequality \eqref{eq:prod} holds in the whole open quadrant, and Lemma \ref{lem:V}(i) alone gives global stability. \qed

\section{Proof of Theorems \ref{thm:main} and \ref{thm:ext}}\label{sec:main}

\subsection{Reductions and notation}

Let $c<1$, $p,q<2$ and $J\le1$. If $r,s\ge2$, not both equal to 2, then $aq=r-p\ge2-p$ and $bp=s-q\ge2-q$ give $cpq>(2-p)(2-q)$, which contradicts $J\le1$.

If $r=s=2$, then $(2-r+ay)(2-s+bx)=cxy$, and the form in the proof of Lemma \ref{lem:V}(i) is only semidefinite. But the terms $-P_1[(X-2)e^X+X+2]$ dropped there are negative for $X\neq0$, and likewise for $Y$, so $\dV(w)<0$ for $w\neq\ws$ still holds. For $r,s\le2$, not both equal to 2, inequality \eqref{eq:prod} holds in the open quadrant and Lemma \ref{lem:V}(i) applies. In both cases the argument in the proof of \eqref{eq:crit} gives $\cA=\{\ws\}$. So let $r>2>s$ from now on; the case $s>2>r$ is symmetric.

Recall $\al=\mu-p$, $\be=aq$ and $\tht=\al/\be$. The eigenvalues satisfy $\max(p,q)<\mu\le2$ and $0<\la<\min(p,q)$, and
\begin{equation}\label{eq:rel}
\al(\mu-q)=cpq,\qquad \mu+\la=p+q,\qquad \mu\la=pq(1-c),\qquad \al<q,\qquad \al\le2-p .
\end{equation}
From $p+aq=r>2\ge\mu$ we get $\al<\be$, so $0<\tht<1$. For a point $w=(x,y)$ of the open quadrant let
\[ t=\frac xp,\quad D=t-1,\quad \tau=\frac yq,\quad A=\al D,\quad B=\be(\tau-1)=a(y-q). \]
Then
\begin{equation}\label{eq:XY}
X=-pD-B,\qquad Y=-q(\tau-1)-\frac{(\mu-q)A}{\be}.
\end{equation}
Let
\[ Z=\al\ln t-\be\ln\tau,\qquad z=A-B . \]
Then the following identity is exact:
\begin{equation}\label{eq:Z}
Z(F(w))-Z(w)=\al X-\be Y=-\la\,z(w).
\end{equation}
Indeed, the coefficient of $D$ in $\al X-\be Y$ is $-\al p+\al(\mu-q)=-\al(p+q-\mu)=-\al\la$, and that of $B$ is $-\al+q=\la$.

\subsection{Logarithmic means}

The change of $V$ has an exact form in which the logarithmic means of the old and the new coordinates play the role of a fixed point. Let
\[ L_1=\frac{x(e^X-1)}{X},\qquad L_2=\frac{y(e^Y-1)}{Y}, \]
with the values $x$ and $y$ for $X=0$ and $Y=0$. Then $F(w)-w=(L_1X,L_2Y)$, and \eqref{eq:dV} becomes
\begin{equation}\label{eq:logmean}
\dV=-\bigl[b\,L_1(2-L_1)X^2-2c\,L_1L_2XY+a\,L_2(2-L_2)Y^2\bigr].
\end{equation}
So $\dV(w)<0$ for $w\neq\ws$ as soon as
\begin{equation}\label{eq:Lcond}
L_1<2,\qquad L_2<2,\qquad cL_1L_2<(2-L_1)(2-L_2),
\end{equation}
that is, as soon as the point $(L_1,L_2)$ satisfies the inequalities \eqref{eq:LS} of a stable fixed point.

\subsection{A slow variable}

\begin{lemma}\label{lem:slow}
Under (B2) we have $Z\le0$ on $\cA$, that is, $(x/p)^\al\le(y/q)^\be$.
\end{lemma}
\begin{proof}
Let $Z$ be maximal over $\cA$ at $F(w)$ with $w\in\cA$. Then $Z(w)\le Z(F(w))$, so $z(w)\le0$ by \eqref{eq:Z}, that is, $A\le B$. For $j>0$ let $\ell_j(u)=j\ln(1+u/j)$ for $u>-j$. By \eqref{eq:Z}
\[ Z(F(w))=\al H(t)-\be H(\tau)=\bigl[\ell_\al(A)-\la A\bigr]-\bigl[\ell_\be(B)-\la B\bigr]. \]
Since $\ell_j(u)$ is increasing in $j$, we have $\ell_\al(A)\le\ell_\be(A)$. The function $u\mapsto\ell_\be(u)-\la u$ has the derivative $1/(1+u/\be)-\la$, which is nonnegative up to the point where $1+u/\be=1/\la$. If $\tau\le1/\la$, then $A\le B$ lies in this range and $Z(F(w))\le0$ follows.

By Lemma \ref{lem:bounds} we have $\tau=y/q\le\ymax/q$ on $\cA$. So the proof is complete if $\la\ymax\le q$. In the second form of (B2) let $1/\la<\tau\le\ymax/q$. The function $H$ is maximal at $1/\la$ and decreases beyond it, so
\[ \be H(\tau)\ge\be H(\ymax/q)\ge\al H(1/\la)\ge\al H(t), \]
and again $Z(F(w))\le0$.
\end{proof}

For $s\le1$ condition (B2) always holds, because $\la\ymax/q=\la s/q\le\la/q<1$.

\subsection{The key estimate}

\begin{proposition}\label{prop:key}
Let $r>2>s$, $c<1$, $p,q<2$, $J\le1$ and let (B1) hold. If $w$ is any point of the open quadrant with $Z(w)\le0$, then $\dV(w)<0$ unless $w=\ws$.
\end{proposition}

The rest of this subsection is the proof. We verify \eqref{eq:Lcond} for $w\neq\ws$.

\paragraph{Reduction to one inequality.} Let
\[ \psi(X)=\frac{X}{e^X-1}=1-\frac X2+\kappa(X),\qquad \kappa(X)=\frac X2\coth\frac X2-1\ge0 . \]
The function $\kappa$ is even, convex and positive for $X\neq0$, and $\psi$ is decreasing. We have $L_1=pt/\psi(X)$ and $L_2=y/\psi(Y)$. Write $l_2=L_2/q$. As $Y\le s<2$, we have $\psi(Y)\ge1-Y/2>0$, so $l_2\le\tau/(1-Y/2)$. With
\[ n=\mu-q=p+\al-q>0\qquad\text{and}\qquad n\tht=\frac{\al n}{\be}=\frac{cpq}{aq}=bp \]
we get from \eqref{eq:XY}
\[ 2-Y-q\tau=2-q+n\tht D>2-q-n\tht=2-q-bp=2-s>0 . \]
Hence
\begin{equation}\label{eq:l2}
ql_2<2\qquad\text{and}\qquad \frac{l_2}{2-ql_2}\le\frac{\tau}{2-q+n\tht D}.
\end{equation}
In particular $L_2<2$. Since $cpq=\al n$, division of $cL_1L_2<(2-L_1)(2-L_2)$ by $2(L_1/p)(2-L_2)$ shows that the remaining parts of \eqref{eq:Lcond} follow from
\begin{equation}\label{eq:E3}
\frac{\psi(X)}{t}>\frac p2+\frac{\al n}{2}\cdot\frac{l_2}{2-ql_2},
\end{equation}
which also gives $L_1<2$. Multiply \eqref{eq:E3} by $2t$ and insert \eqref{eq:l2}, $2\psi(X)=2+pD+B+2\kappa(X)$ and $2-pt+pD=2-p$. So \eqref{eq:E3} follows from $\Omega>0$, where
\begin{equation}\label{eq:Omega}
\Omega:=2-p+B+2\kappa(X)-\frac{\al t\tau n}{2-q+n\tht D},\qquad X=-pD-B .
\end{equation}
Let
\[ \phi=\frac{n}{2-q}\in(0,1],\qquad \zeta=2-p-\al\phi=(2-\mu)+\al(1-\phi)\ge0,\qquad W=B-\phi A . \]
Inserting $B=\phi\al D+W$, $\tau=1+B/\be$ and $1+\phi\tht D-\phi\tht t=1-\phi\tht$ one gets the identity
\begin{equation}\label{eq:Omega2}
\Omega=2\kappa(X)+\zeta+W\,\frac{1-\phi\tht}{1+\phi\tht D}.
\end{equation}
Here $\phi\tht=bp/(2-q)=(s-q)/(2-q)<1$ and $1+\phi\tht D>0$.

The assumption $Z\le0$ means $\tau\ge t^\tht$, that is,
\begin{equation}\label{eq:h}
B\ge\al h,\qquad h:=\frac{t^\tht-1}{\tht}.
\end{equation}
The number $h$ has the sign of $D$ and increases with $\tht$, and $\ln t<h<D$ for $t>1$. We distinguish four cases.

\paragraph{(a) $t=1$.} Then $B\ge0$ and $W=B$. If $B>0$, then $\Omega>0$ by \eqref{eq:Omega2}. If $B=0$, then $w=\ws$.

\paragraph{(b) $t<1$ and $W\ge0$.} By \eqref{eq:Omega2} we have $\Omega\ge0$, with equality only if $X=0$, $\zeta=0$ and $W=0$. But then $X=-pD-\al\phi D=-(2-\zeta)D=-2D\neq0$. So $\Omega>0$.

\paragraph{(c) $t<1$ and $W<0$.} The bound $l_2\le\tau/(1-Y/2)$ is less than 1, since
\[ \tau-1+\frac Y2=\frac{(2-q)B-nA}{2\be}=\frac{(2-q)W}{2\be}<0 . \]
The right side of \eqref{eq:E3} increases with $l_2$, so it is at most its value at $l_2=1$, which is $p/2+\al\phi/2=1-\zeta/2\le1$. Hence $\psi(X)>t$ is enough. With $d=1-t$, \eqref{eq:h} and $p\le2-\al$,
\[ X\le pd-\al h\le(2-\al)d+\al\,\frac{1-t^\tht}{\tht}=2d+\al i(\tht),\qquad i(\tht)=\frac{1-t^\tht}{\tht}-d=\int_t^1(u^{\tht-1}-1)\,du . \]
The quotient $(u^{\tht-1}-1)/(1-\tht)=\int_0^{-\ln u}e^{(1-\tht)v}\,dv$ decreases in $\tht$, so it is at most its limit $1/u-1$ for $\tht\to0$. Therefore $i(\tht)\le(1-\tht)(-\ln t-d)$, and by (B1)
\[ X\le2d-\ln t-d=d-\ln t . \]
As $\psi$ decreases,
\[ \psi(X)\ge\psi(d-\ln t)=\frac{t(d-\ln t)}{e^{1-t}-t}. \]
This is larger than $t$ if and only if $1-\ln t>e^{1-t}$. The last inequality is true for $0<t<1$: both sides are 1 at $t=1$, and the derivatives satisfy $-1/t<-e^{1-t}$ because $te^{1-t}<1$.

\paragraph{(d) $t>1$.} Now $D>0$. This case takes the rest of the proof.

\emph{Reduction to $B=\al h$.} Here $-X=pD+B>0$, and $\kappa(X)$ increases with $|X|$. The derivative of the last fraction of \eqref{eq:Omega} with respect to $B$ is
\[ \frac{\al t\phi}{\be(1+\phi\tht D)}=\frac{\tht t\phi}{1+\phi\tht D}\le\frac{\tht t}{1+\tht D}<1 . \]
So $\Omega$ increases with $B$, and by \eqref{eq:h} we may take $B=\al h$, which gives $\tau=t^\tht=1+\tht h$ and $|X|=pD+\al h$.

\emph{Convexity in $p$.} Fix $t,q,\al,\tht$ and regard $\Omega$ as a function of $p\in[q-\al,2-\al]$, with $n=p-(q-\al)$ and $\phi=n/(2-q)$. Then $\Omega$ is convex in $p$, because $\kappa$ is convex and $n/(2-q+n\tht D)$ is concave in $n$. We use three further facts. First, $\phi\le1$, and $\phi/(1+\phi\tht D)$ increases with $\phi$. Second,
\begin{equation}\label{eq:pphi}
p\ge\phi(2-\al),
\end{equation}
since $p=\phi(2-q)+(q-\al)$ and $q-\al\ge\phi(q-\al)$. Third, $\al<q<2$.

\begin{lemma}\label{lem:kappa}
For $v>0$ we have
\[ \text{(i) }\ 2\kappa(v)>\frac{v^2}{6+v},\qquad \text{(ii) }\ 2\kappa(v)>0.77v-1.01,\qquad \text{(iii) }\ 2\kappa(v)>v-2 . \]
\end{lemma}
\begin{proof}
(i) With $v=2u$ the claim is $u\coth u-1>u^2/(3+u)$, that is, $\tanh u<N(u):=(u^2+3u)/(u^2+u+3)$. This is true for $u\ge3/2$, where $N\ge1$. For $u<3/2$ the function $\artanh N(u)-u$ vanishes at 0, and it is strictly increasing since $N'-(1-N^2)=4u^3/(u^2+u+3)^2>0$.

(ii) The function $f(v)=2\kappa(v)-0.77v$ is convex and $f'(2.9)<0<f'(3)$. So $f$ lies above its tangents at $2.9$ and $3$. On $[2.9,3]$ these are at least $-0.9964$, and outside this interval $f$ is larger than at the nearer endpoint. Hence $f>-0.997>-1.01$.

(iii) This is $\coth(v/2)>1$.
\end{proof}

\subparagraph{(d1) $D\le1.3$.} At the right end $p=2-\al$ the derivative satisfies $d\Omega/dp\le-1+2\kappa'(v)D$ with $v=|X|=(2-\al)D+\al h\le2D$, and $2\kappa'(2D)D\le2\kappa'(2.6)\cdot1.3<0.93$. So the derivative at the right end is negative, and by convexity $\Omega(p)\ge\Omega(2-\al)$ on the whole interval. It remains to show $\Omega>0$ for $p=2-\al$. There $\phi=1$ and $\zeta=0$. With
\[ g=D-h>0,\qquad \omega=\al g, \]
we have $W=-\omega$ and $|X|=2D-\omega$, and \eqref{eq:Omega2} reads
\[ \Omega=2\kappa(2D-\omega)-\omega\,\frac{1-\tht}{1+\tht D}. \]
By Lemma \ref{lem:kappa}(i) it is enough that
\begin{equation}\label{eq:d1}
v^2(1+\tht D)\ge\omega(1-\tht)(6+v),\qquad v=2D-\omega>0 .
\end{equation}
The left side minus the right side decreases in $\omega$ while $v>0$ and $D\le2$, because $\omega(6+2D-\omega)$ increases for $\omega<3+D$. So it suffices to take the largest admissible $\omega$ or any larger value that keeps $v>0$.

\emph{Case $\tht\ge1/2$.} Here $\omega\le2g$ since $\al\le2$. For $\omega=2g$ we have $v=2h$, and \eqref{eq:d1} becomes $h^2(1+\tht D)\ge(1-\tht)g(3+h)$. Let $R=\sqrt t-1$. Then $h\ge2R$, which is the value at $\tht=1/2$, and $g\le D-2R=R^2$. So $h^2\ge4g$, and $4(1+D/2)>(3+D)/2\ge(3+h)/2$ suffices, which is true.

\emph{Case $\tht<1/2$.} Here $\omega\le g/(1-\tht)$ by (B1). Put $\delta=1-\tht$ and $\gamma=2\delta-1\in(0,1)$. We claim that
\[ h\ge\frac{2D}{2+\delta D}. \]
This follows from $(1+D)^\tht\ge\dfrac{2+(1+\tht)D}{2+(1-\tht)D}$. Both sides of this inequality are 1 at $D=0$, and the logarithmic derivative of the right side is
\[ \frac{4\tht}{(2+(1+\tht)D)(2+(1-\tht)D)}\le\frac{\tht}{1+D}. \]
A smaller $h$ makes the bound $g/(1-\tht)$ for $\omega$ larger, so we take equality in the claim. Then
\[ \omega=\frac{D^2}{2+\delta D},\qquad v=\frac{D(4+\gamma D)}{2+\delta D}, \]
and \eqref{eq:d1} becomes
\[ (4+\gamma D)^2\bigl(1+(1-\delta)D\bigr)\ge\delta\bigl[12+(6\delta+4)D+\gamma D^2\bigr]. \]
The left side minus the right side is
\[ 16-12\delta+(8-6\delta^2-4\delta)D+\tfrac72\gamma(1-\gamma)D^2+\gamma^2(1-\delta)D^3 . \]
The sum of the first terms $16-12\delta+(8-6\delta^2-4\delta)D$ is linear in $D$. It is positive at $D=0$, and at $D=2$ it equals $32-20\delta-12\delta^2>0$ for $\delta<1$. So the difference is positive for all $0<D\le2$.

\subparagraph{(d2) $1.3\le D\le1.75$.} We use Lemma \ref{lem:kappa}(ii) with $v=pD+\al h$, then $0.77D\ge1.001$ and $\phi\le1$:
\begin{align*}
\Omega&>0.99+p(0.77D-1)+1.77\al h-\frac{\al t(1+\tht h)\phi}{1+\phi\tht D}\\
&\ge0.99-\al Q_1,\qquad Q_1=\frac{t(1+\tht h)}{1+\tht D}-1.77h .
\end{align*}
If $Q_1\le0$, then $\Omega>0$. Let $Q_1>0$.

\emph{Case $\tht\ge1/2$.} We use $\al\le2$. The quotient $t^\tht/(1+\tht D)$ has the logarithmic derivative
\[ \ln t-\frac{D}{1+\tht D}\ge\ln t-\frac{2D}{2+D}\ge0 \]
with respect to $\tht$, and it equals 1 at $\tht=1$. So $Q_1\le t-1.77\cdot2(\sqrt t-1)$. The right side is convex in $t$, and it is at most $0.472$ at $t=2.3$ and at most $0.422$ at $t=2.75$. So $2Q_1<0.99$.

\emph{Case $\tht\le1/2$.} We use $\al\le1/(1-\tht)$, so it suffices that $0.99(1-\tht)-Q_1>0$. We have
\[ \frac{1+\tht h}{1+\tht D}=1-\frac{\tht(D-h)}{1+\tht D},\qquad D-h\ge(\sqrt t-1)^2,\qquad 1+\tht D\le\frac{t+1}2,\qquad h\ge\ln t+\frac{\tht\ln^2t}2 . \]
So
\[ 0.99(1-\tht)-Q_1\ge\bigl[0.99-t+1.77\ln t\bigr]+\tht\Bigl[\frac{2t(\sqrt t-1)^2}{t+1}+0.885\ln^2t-0.99\Bigr]. \]
The first bracket is concave in $t$, above $0.16$ at $t=2.3$ and above $0.03$ at $t=2.75$. The second bracket increases in $t$ and is above $-0.01$ at $t=2.3$. As $\tht\le1/2$, the sum is above $0.025$.

\subparagraph{(d3) $D\ge1.75$.} By Lemma \ref{lem:kappa}(iii)
\[ \Omega>p(D-1)+2\al h-\frac{\al t(1+\tht h)\phi}{1+\phi\tht D}. \]
Let $E=D-1$. Use \eqref{eq:pphi}, multiply by $1+\phi\tht D$ and divide by $\al$. Then $\Omega>0$ follows from $Q_2\ge0$, where
\[ Q_2=2h+\phi\Bigl[\frac{2(1-\al)E}{\al}-2+\tht hE\Bigr]+\phi^2\Bigl(\frac2\al-1\Bigr)E\tht D,\qquad 0<\phi\le1 . \]
For the coefficient of $\phi$ note that $t=E+2$ and
\[ (2-\al)E+2\al\tht hD-\al t(1+\tht h)=(2-\al)E+\al\tht hE-\al(E+2). \]
Here $h>\ln t\ge\ln2.75>1.011$.

If $\al\le1$, then $Q_2\ge2(h-\phi)>0$.

Let $\al>1$. Then (B1) gives $\al-1\le\tht\al$ and $2/\al-1\ge1-2\tht$, and also $2/\al-1\ge0$. With $u^+=\max(u,0)$ we get
\[ Q_2\ge T(\phi):=2(h-\phi)+\phi\tht E(h-2)+\phi^2\tht E(1-2\tht)^+D . \]
If $h\ge2$, then $T(\phi)>0$. Let $h<2$.

\emph{Case $\tht\ge1/2$.} Then $T$ is decreasing in $\phi$, so $T(\phi)\ge T(1)\ge2(h-1)-E(2-h)$. Let $\rho=\sqrt t$. We have $h\ge2(\rho-1)$, so $\rho<2$, and $\rho\ge\sqrt{2.75}\ge1.658$. As $E=\rho^2-2$, the bound is positive if $2\rho-3>(\rho^2-2)(2-\rho)$. The left side is at least $0.316$, and the right side is at most $0.27$ on $[1.658,2]$.

\emph{Case $\tht<1/2$: reduction to $\phi=1$.} We have
\[ T(\phi)-\phi T(1)=(1-\phi)\bigl[2h-\phi\tht(1-2\tht)ED\bigr],\qquad \tht(1-2\tht)\le\tfrac18 . \]
For $D\le5.9$ we have $D(D-1)/8\le2\ln(1+D)\le2h$, since the left side is convex, the middle is concave, and the first inequality is true at $D=1.75$ and $D=5.9$. For $D>5.9$, $h<2$ forces $\ln t<2$, so $D<6.4$, and $\tht<0.038$ since $h\ge\ln t+\tht\ln^2t/2$ and $\ln t>1.93$. Then $\tht(1-2\tht)ED<1.4<2h$. So the bracket is positive, and it remains to show $T(1)>0$.

\emph{Case $\tht<1/2$: the value at $\phi=1$.} Let $\chi=2\tht\in(0,1)$ and $L=\ln t=\ln(E+2)$. Then
\[ T(1)=2(h-1)+\frac{\chi E}2\bigl[(1-\chi)E-\chi+h-1\bigr],\qquad h-1\ge L-1+\frac{\chi L^2}4 . \]
The resulting lower bound $(1-\chi)E-\chi+L-1+\chi L^2/4$ of the bracket increases with $E$. If the bracket is nonnegative, then $T(1)>0$ because $h>1$. We consider three ranges of $E$.
\begin{itemize}
\item $0.75\le E\le1.2$, where $L\ge1.0116$. The bracket is at least $0.7616-1.4942\chi$, so it is nonnegative for $\chi\le0.5$. If it is negative, then
\[ T(1)\ge0.0232+0.5116\chi-0.6\chi(1.4942\chi-0.7616). \]
This is concave in $\chi$ and positive at $\chi=0.5$ and at $\chi=1$, where it exceeds $0.09$.
\item $1.2\le E\le2.35$, where $L\ge1.1631$. The bracket is at least $1.3631-1.8619\chi$, so it is nonnegative for $\chi\le0.7$. If it is negative, then
\[ T(1)\ge0.3262+0.6764\chi-1.175\chi(1.8619\chi-1.3631), \]
which is concave in $\chi$ and positive at $\chi=0.7$ and $\chi=1$.
\item $E\ge2.35$, where $L\ge1.4701$. The bracket is at least $2.8201-2.8098\chi>0$.
\end{itemize}
This finishes case (d) and the proof of Proposition \ref{prop:key}. \qed

\subsection{Conclusion}

\begin{proof}[Proof of Theorem \ref{thm:ext}]
By Lemma \ref{lem:slow} the set $\cA$ lies in $\{Z\le0\}$. Let $V$ be maximal over $\cA$ at $F(w)$ with $w\in\cA$. Then $V(w)\le V(F(w))$, so Proposition \ref{prop:key} gives $w=\ws$. Hence $V\le0$ on $\cA$ and $\cA=\{\ws\}$. Condition (B1) holds for $q\le1$ since $\al<q$, and for $p\ge1$ since $\al\le2-p$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
If $\ws$ is locally asymptotically stable, then $c<1$, and by Section \ref{sec:cycles} $p,q<2$ and $J\le1$. The same section shows the instability in the other cases. By symmetry let $s\le1$. For $r\le2$ global stability was shown at the beginning of this section. For $r>2$ we have $q<s\le1$, which gives (B1), and (B2) holds for $s\le1$ as noted after Lemma \ref{lem:slow}. So Theorem \ref{thm:ext} applies.
\end{proof}

\section{Scope and open questions}

The conjecture stays open for $1<\min(r,s)<2<\max(r,s)$ outside the conditions of Theorems \ref{thm:ext} and \ref{thm:iter}. The conditions of Theorems \ref{thm:main} and \ref{thm:ext} are explicit. For given parameters the criterion of Theorem \ref{thm:iter} is evaluated numerically in double precision, not in interval arithmetic. Theorem \ref{thm:cycles} says nothing on cycles of length 3 or more, and the stability of the 2-cycle is shown near the bifurcation only. The average Lyapunov theorem is taken from the literature. The proofs are not formalized.

The folder \texttt{laif/ricker-competition-stability} of the repository \url{https://github.com/ssenge/LAIF} contains scripts that compare Theorem \ref{thm:cycles} with numerical 2-cycles, test the lemmas, identities and inequalities on random and extreme parameters, evaluate the criterion of Theorem \ref{thm:iter} and produce Table \ref{tab:share}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}